%% file: c171_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor,balance}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Finite transcripts of Renyi-like chirality probes in trivial gapped states},pdfauthor={Mark Gladden},pdfsubject={Finite-transcript nonidentifiability and mixed perturbation jets}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\spanof}{span}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}

\newcommand{\eval}{\big|_{x=y=1}}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\title{Finite transcripts of R\'enyi-like chirality probes\\in trivial gapped states}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Finite lists of R\'enyi-like phases do not certify chirality in the unrestricted gapped class considered here. Building on the cluster-state counterexamples of Gass and Levin, we construct finite-depth-trivial, uniformly gapped states that realize any finite collection of ordered positive-integer two-power phase values together with any modular commutator. One fixed state realizes the transcript on an expanding sequence of registered squares; its finite local dimension may depend on the target. We also prescribe arbitrary values for finite collections of mixed attenuation derivatives of the $(1,1)$ phase and commutator in a fixed commuting common/differential $ZZ$ plane. At a fixed radius, the corresponding angle derivatives are exactly those allowed by separate parity in the left and right angles. One fixed stack can have zero positive-order angle derivatives through any prescribed finite order at every selected radius, while each fixed small nonzero perturbation in the plane erases its response as the radius grows. Thus finite-order flatness does not imply a size-independent stability neighborhood. The proofs combine response-specific functional independence with local physical inversion and finite stacking. Positive-real replica Hermite interpolation and a periodic registered-cut construction are separate extensions. These results concern the specified scalar phases, not overlap magnitudes, generic stability, or arbitrary finite-copy measurements. Finite algebraic Lean checks support selected steps; the analytic interpolation and infinite-system realization remain outside their scope.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
A bulk wavefunction can contain information about a phase's chiral central charge without making every proposed scalar diagnostic a topological invariant. Kim, Shi, Kato, and Albert introduced the modular-commutator program and its entanglement-bootstrap setting~\cite{kim_etal_prl,kim_etal_prb}. Gass and Levin then constructed local, gapped states with spurious modular commutators~\cite{gass_levin_spurious}. Their R\'enyi-like two-power family extends the observable to positive real replica indices, with an integer-index replica interpretation~\cite{gass_levin_renyi_current}. The inspected version 3 explicitly recognizes fine-tuned counterexamples and discusses a possible generic-state scope. Our construction addresses the unrestricted class of gapped states.

Sheffer, Fan, Stern, Berg, and Ryu raise the possibility of using many replica-index values to distinguish spurious contributions~\cite{sheffer_etal}. This motivates a narrower question: does any \emph{finite} list of such phases, even with the original commutator, force a chiral interpretation in the unrestricted gapped class? Our first theorem answers negatively for the specified two-power family. It turns the known single-gadget mechanism into exact simultaneous interpolation of an arbitrary finite transcript. The required resources are finite but unbounded across transcripts.

A second question concerns local perturbative tests. We split Gass and Levin's disjoint $ZZ$ perturbation into left and right halves and fix their sum and difference before choosing the response targets. These directions commute, but give independent Hamiltonian variations. Arbitrary finite mixed attenuation jets of two selected responses can be prescribed jointly with the integer transcript. The resulting physical jets obey exact parity constraints. High-order zero jets at every selected radius coexist with complete erasure at each fixed small nonzero point of the plane. Thus finite-order flatness does not imply a radius-uniform stability neighborhood.

The general tools are established. Arbitrary-order cancellation is central to composite-pulse constructions~\cite{brown_harrow_chuang}; Low, Yoder, and Chuang explicitly obtain physical real solutions from nonsingular-Jacobian arguments~\cite{low_yoder_chuang}. Richardson-based error mitigation~\cite{temme_bravyi_gambetta} and Russo and Mari's exact multivariate polynomial interpolation formulas~\cite{russo_mari} organize independent noise coordinates and finite total-order constraints. Our task is to prove independence for the particular nonlinear phase and logarithmic commutator responses, then realize the signed controls within physical Bloch balls. A signed estimator alone would not supply that physical realization.

The scope matters. We do not match overlap magnitudes, entire replica curves, arbitrary permutation words, nonzero perturbation nodes, or noncommuting control families. The periodic geometry and positive-real Hermite results are stated separately. Approximate-Markov and refined-defect results impose extra hypotheses and are not contradicted~\cite{yang,sopenko}.

\section{Observables and a physical gadget}\label{sec:model}
Let $A,B,C$ be disjoint regions and $D=(ABC)^c$. Identity extensions of reduced operators are implicit. Fix the orientation and define
\begin{equation}\label{eq:observables}
\begin{aligned}
T_{r,s}(\rho)&=\Tr\rho_{ABC}\rho_{AB}^{\,r}\rho_{BC}^{\,s},\\
\omega_{r,s}&=T_{r,s}/|T_{r,s}|,\\
J(\rho)&=i\Tr\rho_{ABC}[K_{AB},K_{BC}],
\quad K_X=-\log\rho_X .
\end{aligned}
\end{equation}
Logarithms on null spaces are interpreted on support. The active marginals below are full rank. A phase transcript specifies $\omega$, not $T$. For our stacks, a canonical real lift $\Phi_{r,s}$ is the sum of the continuously chosen single-layer phases. Its value modulo $2\pi$ is the observable phase; the lift is not additional measured winding data.

On a chain of $4N+1$ qubits with $N\ge1$, label sites $-2N,\ldots,2N$ and retain the even sites. The endpoints lie in $A,C$, the center in $B$, and the odd sites in $D$. Every negative retained site lies in $A$ or $B$, and every positive retained site lies in $B$ or $C$. Thus $P$ below is supported in $AB$ and meets $A$, while $Q$ is supported in $BC$ and meets $C$. Write
\begin{equation}\label{eq:paulis}
\begin{aligned}
P&=\prod_{i=-2N,-2N+2,\ldots,0}X_i,\\
Q&=Z_0\prod_{i=2,4,\ldots,2N}X_i,\qquad R=iPQ.
\end{aligned}
\end{equation}
These are pairwise anticommuting Hermitian involutions. For
\begin{equation}\label{eq:physical}
a,b>0,\qquad a^2+b^2+g^2<1,
\end{equation}
the retained state and its marginal factors are
\begin{equation}\label{eq:rho0}
\begin{gathered}
\rho=2^{-(2N+1)}(I+aP+bQ+gR),\\
\rho_{AB}\propto I+aP,\qquad\rho_{BC}\propto I+bQ.
\end{gathered}
\end{equation}
The local circuit and string mechanism are due to Gass and Levin~\cite{gass_levin_spurious}. We use a strict-interior central Bloch input rather than only a pure central input. Prepare its local purification with an adjacent ancilla, apply $\mathrm{CNOT}_{1\to0}$, and apply $CZ$ on the other nearest-neighbor edges to noncentral plus states. Tracing the odd sites and ancilla yields \eqref{eq:rho0}. Appendix~\ref{app:geometry} gives the preparation and one-state embedding. This is a bounded-depth, bounded-range circuit, not an assumption that an effective density matrix can be installed locally.

For $r>0$ let
\begin{equation}\label{eq:pqu}
\begin{aligned}
p_r(a)&=\tfrac12[(1+a)^r+(1-a)^r],\\
q_r(a)&=\tfrac12[(1+a)^r-(1-a)^r],\\
\nu_r(a)&=q_r(a)/p_r(a)=\tanh(r\atanh a).
\end{aligned}
\end{equation}
Two-involution functional calculus gives the positive-prefactor overlap
\begin{equation}\label{eq:overlap0}
p_r(a)p_s(b)+a q_r(a)p_s(b)+b p_r(a)q_s(b)
-i g q_r(a)q_s(b).
\end{equation}
Consequently
\begin{equation}\label{eq:responses0}
\begin{aligned}
\phi_{r,s}&=-\arctan(gf_{r,s}),\\
f_{r,s}(a,b)&=\frac{\nu_r(a)\nu_s(b)}{1+a\nu_r(a)+b\nu_s(b)},\\
J&=g h(a,b),\qquad h=2\atanh(a)\atanh(b).
\end{aligned}
\end{equation}
The sign follows $PQ=-iR$. The real part of \eqref{eq:overlap0} is positive. Individual overlaps never vanish; products can nevertheless be very small. The observable family, multiplicativity, and pure-three-region positivity are established in Ref.~\cite{gass_levin_renyi_current}; the related gadget response appears in Appendix I of Ref.~\cite{sheffer_etal}. Tensor products add $J$ and the canonical phase lifts.

\section{Exact finite transcript interpolation}\label{sec:finite}
\begin{theorem}[One state with an arbitrary finite transcript]\label{thm:finite}
Let $S\subset\N_{>0}^2$ be finite with distinct ordered pairs. For any $v_{r,s}\in\R$, $(r,s)\in S$, and $J_*\in\R$, there is a single pure ground state of a two-dimensional local Hamiltonian with finite local dimension, bounded interaction range, and gap $2$, in the finite-depth-local-unitary phase of a product state, such that
\begin{equation}\label{eq:targets}
\Phi_{r,s}=v_{r,s}\quad((r,s)\in S),\qquad J=J_*
\end{equation}
at every radius in a fixed sequence of expanding centered squares partitioned by three fixed wedges. The stack and local dimension may depend on the target, but not on the radius.
\end{theorem}
Here triviality supplies $c_-=0$. Spatial inhomogeneity and microscopic registration of the cuts are deliberate. The statement gives no universal layer budget, no prescribed magnitude, and no result for every possible finite-copy observable.

\subsection{The independence calculation}
\begin{lemma}\label{lem:integer}
On $\mathcal U=\{a,b>0:a^2+b^2<1\}$, every finite family of distinct $f_{r,s}$ with positive integer indices, together with $h$, is linearly independent over $\R$.
\end{lemma}
\begin{proof}
Suppose a constant linear combination vanishes. Set
\begin{equation}\label{eq:Ar}
A_r(a)=1+a\nu_r(a)=p_{r+1}(a)/p_r(a).
\end{equation}
Expansion near $b=0$ gives
\begin{equation}\label{eq:series}
f_{r,s}=\nu_r(a)\sum_{\ell\ge0}
\frac{(-1)^\ell b^\ell\nu_s(b)^{\ell+1}}{A_r(a)^{\ell+1}}.
\end{equation}
Because $\nu_s(b)=sb+O(b^3)$, the coefficient of $b^{2k+1}$ has highest $A_r$-pole order $k+1$ from $\ell=k$, with weight proportional to $s^{k+1}$. Terms with $\ell<k$ have smaller pole order, and $\ell>k$ cannot contribute.

Take the largest first index $r_*$ still present and
\begin{equation}\label{eq:pole}
a_*=i\tan\frac{\pi}{2(r_*+1)}.
\end{equation}
At this point $A_{r_*}$ has a simple zero and $\nu_{r_*}$ is finite and nonzero. Every smaller-$r$ term is analytic there. The factor $\atanh a$ is also analytic at this imaginary point. These assertions follow directly from the zeros of $(1+a)^m+(1-a)^m$. Analytic continuation of the coefficient identity therefore forces
\begin{equation}\label{eq:moments}
\sum_s c_{r_*,s}s^{k+1}=0\qquad(k\ge0).
\end{equation}
For the finitely many distinct positive $s$ nodes, the first such equations form a Vandermonde matrix times a nonzero diagonal. All $c_{r_*,s}$ vanish. Descending in $r$ removes every phase function, then the coefficient of $h$ vanishes.
\end{proof}

\subsection{Physical inversion before amplification}
Independence implies that $d=|S|+1$ points $(a_j,b_j)\in\mathcal U$ have an invertible evaluation matrix. Otherwise the span of all evaluation vectors would lie in a proper linear subspace and yield a constant relation. Use one gadget at each point and vary only $g_j$. The response map at $g=0$ has columns consisting of $-f_{r,s}(a_j,b_j)$ and $h(a_j,b_j)$, hence an invertible Jacobian.

Choose strictly positive Bloch margins before applying the real inverse function theorem. A neighborhood of the zero transcript is then attained within all physical balls \eqref{eq:physical}. For an arbitrary target $v$, choose an integer $L$ so that $v/L$ lies in that neighborhood, realize it, and take $L$ identical copies of the stack. Additivity gives $v$ exactly. This order of steps is essential: amplification is not a way to legitimize an unphysical root. The proof gives no useful quantitative bound on $L$.

\subsection{A fixed system at every selected radius}
At row $j\ge1$, use $N=j$ and positions
\begin{equation}\label{eq:positions}
(i,3j-\tfrac14)\ (i\text{ even}),\quad
(i,3j+\tfrac14)\ (i\text{ odd}),
\end{equation}
with ancilla at $(0,3j+\tfrac34)$. The chain has $-2j\le i\le2j$. The square of radius $3j$ contains exactly the even sites of its own row, all of each earlier row, and none of each later row. Above the origin take $B$ to be $|x|<y/3$, with $A,C$ to its left and right; continue the three wedges below the origin. The center of the active row is in $B$ and its endpoints in $A,C$.

Earlier rows are pure $ABC$ components. Schmidt duality turns their two-power expectation into that of commuting positive operators on $A,C$, so they contribute positive magnitude, zero phase, and zero $J$~\cite{gass_levin_renyi_current}. Later rows are in $D$. Only the active row contributes to the transcript. Apply the same finite stack on every row. The resulting finite-depth quasi-local automorphism transports the product parent dynamics and its unique GNS ground state and gap $2$. We do not interpret the infinite sum as a bounded Hamiltonian operator or assume global operator-norm continuity. Figure~\ref{fig:geometry} depicts the registration.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{geometry.pdf}
\caption{Fixed-row registration at $j=4$, $R=12$. Filled circles are even retained sites; open circles are odd sites; diamonds are purification ancillas. The active row straddles the square boundary. Earlier rows, including their ancillas, are wholly inside; later rows are outside. Dashed rays are the upper $B$-wedge boundaries. Only the upper portion of the fixed geometry is shown.}\label{fig:geometry}
\end{figure}

\section{A fixed commuting perturbation plane}\label{sec:plane}
For left and right windows $M_L,M_R<N$, define
\begin{equation}\label{eq:generators}
\begin{aligned}
G_L&=\tfrac12\sum_{k=1}^{M_L}Z_{-2k}Z_{-2k+1},\\
G_R&=\tfrac12\sum_{k=1}^{M_R}Z_{2k-1}Z_{2k},\\
G_+&=G_L+G_R,\qquad G_-=G_L-G_R.
\end{aligned}
\end{equation}
All pairs are disjoint. The two parameters give
\begin{equation}\label{eq:angles}
\begin{aligned}
U(\theta,\epsilon)&=e^{-i(\theta G_++\epsilon G_-)}
=e^{-i\alpha G_L}e^{-i\beta G_R},\\
\alpha&=\theta+\epsilon,\qquad\beta=\theta-\epsilon.
\end{aligned}
\end{equation}
The angles $\alpha$ and $\beta$ act on the left and right halves of the chain; the term half-angle below refers to this spatial split. On row $j$ fix $M_L=M_R=M_j=\lfloor j/4\rfloor$ before selecting Bloch parameters or targets, and repeat the same interaction rule on every chosen layer. This extends the disjoint-$ZZ$ instability of Ref.~\cite{gass_levin_spurious}. Common/differential coordinates for commuting local generators are familiar in sensing~\cite{landini_etal,proctor_etal_long}; this coordinate change is not itself a new control mechanism.

For nonempty windows, ordinary left and right parent terms acquire sine components with coefficient derivatives
\begin{equation}\label{eq:rank}
\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad \det=-2.
\end{equation}
The interaction therefore has rank two at the origin, although $[G_+,G_-]=0$. This rank is not a claim of nonzero response gradients or of arbitrary tester-chosen directions.

\subsection{Full asymmetric response}
Set
\begin{equation}\label{eq:attenuation}
\lambda_L=\cos^{M_L}\alpha,\quad\lambda_R=\cos^{M_R}\beta,
\qquad x=\lambda_L^2,\quad y=\lambda_R^2.
\end{equation}
Let $L_0,T_0$ be the left and right termination sums in the prefix expansion. They satisfy $L_0^2=(1-x)I$, $T_0^2=(1-y)I$, $\{P,L_0\}=\{Q,T_0\}=0$, and $[L_0,Q]=[T_0,P]=[L_0,T_0]=0$. The complete retained density is
\begin{equation}\label{eq:rhoasym}
\begin{aligned}
2^{2N+1}\rho={}&(I+L_0)(I+T_0)\\
&+a\lambda_LP(I+T_0)+b\lambda_R(I+L_0)Q\\
&+g\lambda_L\lambda_RR.
\end{aligned}
\end{equation}
In particular $L_0T_0$, $a\lambda_LPT_0$, and $b\lambda_RL_0Q$ cannot be dropped. Appendix~\ref{app:density} derives this expression and confines the comparison with Ref.~\cite{gass_levin_spurious} to its inspected arXiv version.

Put $d_A^2=1-(1-a^2)x$, $d_B^2=1-(1-b^2)y$. The normalized marginal involutions have cross moment $\kappa-i\eta$, where
\begin{equation}\label{eq:kappaeta}
\begin{aligned}
\kappa&=\frac{(1-x)(1-y)+a^2x(1-y)+b^2y(1-x)}{d_Ad_B},\\
\eta&=\frac{abgxy}{d_Ad_B}.
\end{aligned}
\end{equation}
For $u=\tanh(r\atanh d_A)$, $v=\tanh(s\atanh d_B)$, the positive-prefactor overlap is $1+d_Au+d_Bv+(\kappa-i\eta)uv$. Its real part is positive on the physical domain. In particular,
\begin{equation}\label{eq:FH}
\begin{aligned}
\phi_{1,1}&=-\arctan(gF),\qquad J=gH,\\
F&=abxy/D,\\
H&=2abxy\mathcal A(d_A)\mathcal A(d_B),\\
D&=4-2(1-a^2)x-2(1-b^2)y\\
&\hspace{3em}+(1-a^2-b^2)xy,\\
\mathcal A(z)&=\atanh(z)/z.
\end{aligned}
\end{equation}
The function $\mathcal A$ has its continuous value $1$ at zero. At $x=y=1$, $F=f_{1,1}$ and $H=h$.

\begin{theorem}[Joint mixed attenuation jets]\label{thm:mixed}
Fix the interaction rules \eqref{eq:generators}--\eqref{eq:angles}. Let $S\subset\N_{>0}^2$ be finite, contain $(1,1)$, and have distinct pairs. Let $\mathcal P\subset\N^2\setminus\{(0,0)\}$ and $\mathcal Q\subset\N^2$ be finite sets of distinct multi-indices. Any real values of
\begin{equation}\label{eq:jettranscript}
\left(\{\Phi_{r,s}(1,1)\}_{S},\quad
\{\partial_x^i\partial_y^j\Phi_{1,1}\eval\}_{\mathcal P},\quad
\{\partial_x^i\partial_y^jJ\eval\}_{\mathcal Q}\right)
\end{equation}
are attained by a finite strict-interior stack. The stack is fixed across the selected radii in the row construction.
\end{theorem}
We take $\N=\{0,1,\ldots\}$. The zero-order $(1,1)$ phase is counted only in $S$. The derivatives in \eqref{eq:jettranscript} belong to $\Phi_{1,1}$ and $J$, not every phase in $S$. Attenuation values above one are an analytic continuation used to define endpoint derivatives, not physical gates. No claim here combines replica Hermite data with these perturbation jets.

\subsection{Why all mixed controls are independent}\label{sec:proofmixed}
At $g=0$ the tangent functions are $-f_{r,s}$, the selected derivatives of $-F$, and the selected derivatives of $H$. The proof has three successive eliminations.

First remove $H$ derivatives by independent logarithmic monodromies. Write $z=1-a^2$, $w=1-b^2$. Near $a=b=1$, after analytic continuation from $\mathcal U$, choose fixed loops and one common small $x,y$ polydisc. The branch identity
\begin{equation}\label{eq:branch}
\atanh d_A=\log(1+d_A)-\tfrac12\log(1-a^2)-\tfrac12\log x
\end{equation}
shows that the $a$ loop shifts its logarithm by $-\pi i$, independently of the $b$ loop. The double difference of $H$ is
\begin{equation}\label{eq:monodromy}
-\frac{2\pi^2abxy}{\sqrt{(1-zx)(1-wy)}}.
\end{equation}
Rational phase tangents have no monodromy. Differentiating the explicit branch identity justifies commuting these fixed continuations with the finite derivatives. Expanding in independent $z,w$, a relation among $H$ derivatives would give
\begin{equation}\label{eq:falling}
\sum_{i,j}c_{ij}\fall{m+1}{i}\fall{n+1}{j}=0
\quad(m,n\ge0).
\end{equation}
Products of falling-factorial bases are independent. Thus every $c_{ij}$ vanishes. A diagonal restriction $m=n$ would not suffice.

Next separate the nonconstant phase jets by pole order on $C=1+a^2+b^2=0$. For $n=i+j$,
\begin{equation}\label{eq:residue}
\begin{aligned}
\partial_x^i\partial_y^jF\eval
={}&\frac{(-1)^n n!2^n ab\,a^{2i}b^{2j}}{C^{n+1}}\\
&+\text{terms of pole order at most }n.
\end{aligned}
\end{equation}
At a generic conic point $ab\ne0$. With $A=a^2$, $B=b^2=-1-A$, the entire order-$n$ shell reduces to
\begin{equation}\label{eq:shell}
A^i(-1-A)^{n-i},\qquad i=0,\ldots,n.
\end{equation}
Their coefficient matrix in increasing powers of $A$ is triangular, with nonzero diagonal $(-1)^{n-i}$. Hence a complete shell, not just one directional residue, is independent.

An integer tangent has denominator
\begin{equation}\label{eq:integerD}
D_{r,s}=p_r(a)p_s(b)+a q_r(a)p_s(b)+b p_r(a)q_s(b).
\end{equation}
If $C^2$ divided it, setting $a=0$ would make $(1+b^2)^2$ divide the nonzero squarefree polynomial $p_{s+1}(b)$. This is impossible. Integer tangents therefore have at most a simple conic pole; cancellation can only reduce the order. Remove the largest derivative shell and descend to order one. Finally Lemma~\ref{lem:integer} removes the remaining integer functions. Appendix~\ref{app:independence} details the squarefree and continuation steps.

Functional independence now gives $d=|S|+|\mathcal P|+|\mathcal Q|$ physical evaluation points. Apply the same strict-interior inverse-function argument, then integer amplification. For complete jets through total order $K$ of both selected responses, $d=|S|+(K+1)(K+2)-1$ before amplification. This count is neither minimal nor a practical bound on final layers.

\section{Physical jets and the size limit}\label{sec:limits}
The distinction between attenuation and angle variables changes the quantifiers. For either additive response $\mathcal R=\Phi_{1,1}$ or $J$ and equal windows,
\begin{equation}\label{eq:RM}
\mathcal R_M(\theta,\epsilon)
=\mathcal R\bigl(\cos^{2M}(\theta+\epsilon),\cos^{2M}(\theta-\epsilon)\bigr).
\end{equation}
It is even separately in $\alpha$ and $\beta$. Thus
\begin{equation}\label{eq:identities}
\begin{aligned}
\mathcal R_M(\theta,\epsilon)&=\mathcal R_M(\epsilon,\theta)
=\mathcal R_M(-\theta,-\epsilon),\\
(\mathcal R_M)_{\theta\theta}&=(\mathcal R_M)_{\epsilon\epsilon}
=-2M(\mathcal R_x+\mathcal R_y),\\
(\mathcal R_M)_{\theta\epsilon}&=-2M(\mathcal R_x-\mathcal R_y)
\end{aligned}
\end{equation}
at the origin. First derivatives and all odd total degrees vanish.

\begin{corollary}[Compatible jets at one radius]\label{cor:compatible}
For one fixed $M\ge1$, Theorem~\ref{thm:mixed} realizes every finite physical jet of $\Phi_{1,1}$ and $J$ compatible with separate half-angle parity, jointly with the specified integer phase transcript. At homogeneous degree $2n$ the allowed space is
\begin{equation}\label{eq:compatible}
\spanof\{(\theta+\epsilon)^{2i}(\theta-\epsilon)^{2(n-i)}:0\le i\le n\},
\end{equation}
of dimension $n+1$, not the full dimension $2n+1$.
\end{corollary}
Indeed, in $u=\alpha^2,v=\beta^2$, each substitution $\cos^{2M}\sqrt u$ has derivative $-M$ at zero. Its finite-jet map is triangular and invertible. Figure~\ref{fig:jets} shows the dimension restriction.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{jets.pdf}
\caption{Parity restriction on physical jets. The invertible change to the left and right angles is followed by attenuation that is even in each angle. At homogeneous degree $2n$, the compatible space has dimension $n+1$, compared with $2n+1$ for a general polynomial in two variables. Odd total degrees vanish. The bars show exact dimensions, not fitted response data.}\label{fig:jets}
\end{figure}

\begin{corollary}[Zero jets at all selected radii]\label{cor:zero}
For any finite $K$, one fixed stack can have the desired unperturbed integer transcript and $J$, with every positive-order physical mixed derivative of $\Phi_{1,1}$ and $J$ through degree $2K+1$ zero at every selected radius.
\end{corollary}
Choose all nonconstant attenuation derivatives through total order $K$ to be zero. Since $x-1,y-1$ have physical order two,
\begin{equation}\label{eq:remainder}
\mathcal R_M(\theta,\epsilon)=\mathcal R(1,1)
+O_M\bigl((|\theta|+|\epsilon|)^{2K+2}\bigr).
\end{equation}
Rows with $M=0$ are constant. The remainder constant is not uniform in $M$.

\begin{proposition}[Nonzero all-radius jet obstruction]\label{prop:polynomial}
For a fixed finite stack, each physical coefficient of degree $2n>0$ is a polynomial in $M$ of degree at most $n$ with zero constant term. If it equals a fixed target $c$ at $n+1$ distinct positive window sizes, then $c=0$. In particular, no nonzero positive-order physical jet can be constant at all selected radii.
\end{proposition}
\begin{proof}
Write $\ell(u)=2\log\cos\sqrt u=-u-u^2/6-\cdots$. Every coefficient of $u^k$ in $e^{M\ell(u)}-1$ is a polynomial of $M$-degree at most $k$ and vanishes at $M=0$. In the analytic expansion of $\mathcal R(1+X,1+Y)$ only finitely many $X^iY^j$, $i+j\le n$, affect degree $n$ in $u,v$. Their coefficients inherit both properties. The linear half-angle change preserves them. If the polynomial minus $c$ has $n+1$ distinct roots, it is zero identically; evaluation at $M=0$ gives $c=0$.
\end{proof}
Distinct window sizes are essential. Repeated radii with the same $M$ do not supply this conclusion. The unrestricted constant unperturbed transcript is unaffected.

\subsection{Uniform erasure even with retuning}
\begin{proposition}\label{prop:erasure}
For one physical layer, $0<x,y\le1$, and all $r,s>0$,
\begin{equation}\label{eq:phasebound}
|\phi_{r,s}|\le |\eta|\le\sqrt{xy}.
\end{equation}
When $x<1$, also $|\phi_{r,s}|\le x\sqrt y/(2\sqrt{1-x})$, with the symmetric bound when $y<1$. Moreover,
\begin{equation}\label{eq:Jbound}
|J|\le\frac12\min\{x[3+\log(1/x)],\ y[3+\log(1/y)]\}.
\end{equation}
These bounds are uniform over physical Bloch parameters, including boundary-approaching retuning.
\end{proposition}
The phase follows from $u,v\le1$, $\kappa\ge0$, $d_A\ge a\sqrt x$, and $d_B\ge b\sqrt y$. The sharper half-ray estimate uses $d_A\ge\sqrt{1-x}$ and $|ag|\le1/2$. Appendix~\ref{app:bounds} proves \eqref{eq:Jbound}, including control of the boundary logarithms.

For $G$ layers multiply these bounds by $G$. At any fixed nonzero $(\theta,\epsilon)$ with $|\theta\pm\epsilon|<\pi/2$, at least one half angle is nonzero. As $M_j\to\infty$, at least one of $x,y$ tends to zero. Thus every positive-replica phase is erased uniformly in its indices, and $J\to0$. This also holds for separately retuned stacks with bounded $G$. On $y=1$, maintaining a circular phase distance at least $\delta>0$ or $|J|\ge\delta$ respectively requires
\begin{equation}\label{eq:resources}
G\ge\frac{2\delta\sqrt{1-x}}{x},\qquad
G\ge\frac{2\delta}{x[3+\log(1/x)]}.
\end{equation}
These are necessary bounds for this gadget family. They are not universal circuit lower bounds or matching synthesis costs. Along $x=y=\tau$, the stronger phase estimate is
\begin{equation}\label{eq:diagonalbound}
\sup_{r,s>0}|\Phi_{r,s}|\le\frac{G\tau^2}{3\sqrt3(1-\tau)}.
\end{equation}
No magnitude lower bound or finite-sampling protocol is supplied.

\subsection{A shrinking crossover}
For a fixed stack, on compact $u,v$ sets,
\begin{equation}\label{eq:scaling}
\begin{aligned}
&\mathcal R_M(u/\sqrt M,v/\sqrt M)\\
&\quad=\mathcal R\bigl(e^{-(u+v)^2},e^{-(u-v)^2}\bigr)+O(M^{-1}).
\end{aligned}
\end{equation}
This follows from $2M\log\cos(t/\sqrt M)=-t^2-t^4/(6M)+O(M^{-2})$ and analyticity on the resulting compact attenuation range. For a nonzero diagonal response, the first contact with any fixed positive tolerance threshold for the absolute change from its initial value scales as $M^{-1/2}$, provided the tolerance is below the initial magnitude and independent of $M$; no monotonicity of the response is needed (Appendix~\ref{app:bounds}). Figure~\ref{fig:crossover} illustrates the exact map for one layer without cancelled jets.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{crossover.pdf}
\caption{Exact $J$ for a single illustrative layer with $(a,b,g)=(0.4,0.3,0.2)$ along $\epsilon=0$, normalized by $J(0)$. Left: the physical-angle profile narrows as $M$ increases. Right: plotting against $z=\sqrt M\,\theta$ approaches $J(e^{-z^2},e^{-z^2})/J(1,1)$ (dashed). The layer has no cancelled jets. For any fixed stack with $J(1,1)\ne0$, Appendix~\ref{app:bounds} proves that the first absolute change $\delta$ from $J(1,1)$ occurs at angle of order $M^{-1/2}$ when $0<\delta<|J(1,1)|$ is independent of $M$. This includes finite-order-flat stacks with nonzero response.}\label{fig:crossover}
\end{figure}

\section{Other transcripts and hypothesis boundaries}\label{sec:boundaries}
\subsection{Two separate extensions}
\begin{theorem}[Positive-real replica Hermite data]\label{thm:hermite}
For a finite set of distinct labels $(r,s,p,q)$ with $r,s>0$ and $p,q\in\N$, arbitrary real values of $\partial_r^p\partial_s^q\Phi_{r,s}$ and $J$ are realized by a finite strict-interior stack and the fixed-row construction.
\end{theorem}
Appendix~\ref{app:hermite} proves the confluent pole argument. Strict positivity is essential: at $r=s=0$,
\begin{equation}\label{eq:boundaryidentity}
\partial_r\partial_s\Phi_{r,s}\big|_{(0,0)}=-J/2.
\end{equation}
Replica derivatives at positive real nodes are mathematical probes; the statement does not assert a direct finite-copy measurement of those derivatives. It is not a joint Hermite-plus-perturbation theorem.

Separately, the local purification can be attached at the control endpoint of each periodic blue edge in the honeycomb circuit of Ref.~\cite{gass_levin_spurious}. Its published registered protruding cuts leave one four-region active component; the ancillary replacement preserves the support reduction. This gives the integer and positive-real Hermite transcripts in a periodic parent along \emph{that} cut family (Appendix~\ref{app:periodic}). It does not make Theorem~\ref{thm:mixed} periodic, nor replace the registered geometry by smooth or freely displaced cuts.

\subsection{What a finite oracle can conclude}\label{sec:oracle}
Consider a deterministic terminating procedure whose only state-dependent inputs are the specified scalar phases and $J$ at one fixed registered partition. It may choose replica labels adaptively, including the positive-node derivatives admitted in Theorem~\ref{thm:hermite}, but receives no dimension or layer bound, overlap magnitudes, further model data, or separately radius-labelled values. Its run on a benchmark queries finitely many distinct labels. Theorem~\ref{thm:finite}, or Theorem~\ref{thm:hermite} for those derivatives, supplies a trivial state with exactly the same answers. Induction along the query history gives the same subsequent queries and final decision. An accepted transcript alone therefore cannot universally certify chirality in this observational model. The construction repeats that transcript along the selected cut family; it does not interpolate arbitrary different finite-radius benchmark values. This is an exact scalar-oracle statement, not a lower bound for all measurements on a bounded number of copies.

The distinction from quantum moment estimation is substantive. Truncated moment problems retain positivity and support constraints~\cite{bohnet_waldraff_etal}; replica-limited estimation lower bounds compare a broader measurement model and keep dimension and precision explicit~\cite{ye_liu_deng}. Likewise, system-identification results use specified model classes and input-output or time-trace information~\cite{burgarth_yuasa,zhang_sarovar_hamiltonian,zhang_sarovar_open}. Our finite-jet theorem does not interpolate arbitrary finite-time or nonzero-noise nodes. Zang's modular-flow generating function relates a replica-boundary derivative to a temporal response~\cite{zang_modular_flow}; its boundary point and state-dependent modular flow are outside our positive-node and fixed-$ZZ$ statements.

\subsection{Conditional and refined routes remain open}
Earlier spurious entropy mechanisms already show why short ordinary correlations or a cancellation geometry alone need care~\cite{zou_haah,williamson_dua_cheng}. The present interpolation does not establish the uniform approximate-Markov conditions in Yang's analysis~\cite{yang}. That work also distinguishes absolute overlap error from the relative error or magnitude lower bound needed to control phase. We have not computed the full construction's approximate-A1 defect for every required geometry, so we do not claim a quantitative violation of those hypotheses.

Sopenko's refined index uses reflection-positive representatives, canonical charge selection, and cone-local defect implementations~\cite{sopenko}. In the inspected version 2, symmetric cone repairs and commutation of disjoint-cone implementers support representative and choice independence. The compatible-index construction is distinct from the further conjectured reduction to a particular integer subgroup. None is refuted by matching raw two-power phases. Sopenko's canonical-purification locality issue is also distinct from the explicitly local finite ancilla used here.

Other geometric probes require separate analysis, including twist correlators~\cite{zang} and locally-achiral constructions~\cite{sheffer_locally_achiral}. Our pure-spectator argument already fails for a specific asymmetric alternating word, with an exact nonreal expectation (Appendix~\ref{app:controls}). Therefore there is no proved extension to every finite replica-permutation observable.

\section{Evidence and formal scope}\label{sec:verification}
The two main existence theorems rest on analytic proofs, not on numerical rank or root residuals. Finite dense-state checks, exact Gaussian-integer Pauli certificates, independent residue controls, and frozen-decimal response evaluations test particular steps. They do not certify the infinite construction or the full interpolation theorem.

\nobalance % Typesetting only: avoid balance package output-box overflow.
A scoped Lean supplement recompiled 34 inherited named statements and added 34 named statements in four primary modules. The inherited modules concern local gates, prefix classification, products of local traces, and an explicit no-common-zero expression. The new modules connect the standard replica polynomial and its actual derivative to that certificate, prove standard squarefreeness, establish a denominator-specialization divisibility exclusion, and verify the full asymmetric $4\times4$ complex matrix trace algebra. Helpers count as statements, not independent physical theorems. A clean compiled-object import and five instantiated acceptance examples passed; three deliberately false controls were rejected.

The reported axiom union is \texttt{propext}, \texttt{Classical.\allowbreak choice}, and \texttt{Quot.sound}, with no \texttt{sorryAx} or custom axioms. Lean 4.35.0 and the exact mathlib revision are recorded in Appendix~\ref{app:formal}. The many-qubit prepared-density join, meromorphic pole order, logarithmic continuation, functional independence, real inverse function theorem, physical-jet substitution, infinite geometry, and GNS gap transport remain analytic. The full physical theorem is not Lean-verified.

The retained 46,137,344-layer axial-flat numerical construction is an adverse control, not a mixed-flat witness. At its frozen decimals,
\begin{equation}\label{eq:adverse}
\begin{aligned}
M^{-1}\partial_\theta\partial_\epsilon\Phi_{1,1}&\simeq32094.620752,\\
M^{-1}\partial_\theta\partial_\epsilon J&\simeq65079.622309.
\end{aligned}
\end{equation}
Both coordinate axes see only $x=y$, so axis flatness leaves the mixed difference in \eqref{eq:identities} uncontrolled. No explicit interval-certified mixed-flat stack is supplied. The mathematical existence proof does not convert these approximate roots into exact witnesses.

\section{Discussion}
Finite consistency among the selected phases cannot identify chirality in the permissive class used here. The obstruction survives adding the modular commutator and any prescribed finite order of mixed flatness in the fixed commuting plane. Its physical interpretation is constrained by the opposing limit: every fixed small nonzero perturbation in that plane erases a fixed stack's response while leaving it gapped and trivial.

The central mathematical work is the integer pole/Vandermonde argument and the mixed logarithmic-monodromy/conic-shell argument, together with physical inversion and the one-state geometry. Stacking, local inversion, multivariate interpolation, common/differential coordinates, and individual spurious responses are established ingredients. The remaining questions include quantitative synthesis resources, overlap magnitudes and sampling cost, a certified mixed-flat witness, other observables, and broader perturbation or geometry hypotheses. A focused specialist proof and priority assessment is still needed; this manuscript does not claim external validation or submission readiness.

\section*{Research method and contributions}
Mark Gladden directed the research workflow at EQP AI and supervised its research selection, criticism, formalization, and manuscript preparation. OpenAI models contributed substantively to derivations, proof drafts, code, literature comparison, criticism, formalization, and writing. Internal AI criticism is not independent human peer review. The analytic arguments outside the stated formal scope have not been independently validated by an external mathematical referee. No claim about a measured total computational cost or the effectiveness of the research workflow is made here.

\section*{Acknowledgments and availability}
The author acknowledges the cited researchers for the mechanisms, observables, methods, and conditional constructions used or compared here, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. A review package accompanies the manuscript with editable source, figure scripts and data, a versioned source index, evidence mappings, and scoped verification receipts. It has not been publicly deposited; no public repository or DOI is claimed.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\input{appendices.tex}
\clearpage
\small
\setlength{\bibsep}{3pt plus 1pt}
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}

%% file: appendices.tex
\section{Local preparation and the fixed-row system}\label{app:geometry}
\subsection{Purification and bounded-depth preparation}
Let $\sigma_0=(I+aX+gY+bZ)/2$ with \eqref{eq:physical}. A normalized vectorization of $\sqrt{\sigma_0}$ purifies it on the center qubit and one neighboring ancilla. Completing this vector to an orthonormal basis gives a two-qubit preparation unitary. This is an ordinary local unitary on a product input, with no postselection. All noncentral core sites start in $|+\rangle$. Apply $\mathrm{CNOT}_{1\to0}$ and $CZ$ on all other nearest-neighbor edges. Two edge colors suffice for the $CZ$ layer. The depth is bounded independently of $N$.

The cluster stabilizer expansion, after tracing odd sites and the ancilla, retains the central input's $X,Y,Z$ coefficients as the three strings $P,R,Q$. Every other nonidentity component has nontrivial Pauli support on a traced site and vanishes. This yields \eqref{eq:rho0}, with eigenvalues $2^{-(2N+1)}(1\pm\sqrt{a^2+b^2+g^2})$. Both are strictly positive. The marginal reductions retain only their displayed involutions. This physical identification is an analytic circuit/partial-trace statement; the finite formal gate and trace identities do not alone prove the all-size identification.

Choose an onsite product parent $H_0=-\sum_v Z_v$, after including any needed onsite input rotations in the circuit. Its local terms have norm one, commute, and have excitation gap $2$. Conjugation by the preparation circuit preserves their commutation, norms, and finite-volume spectrum; it enlarges support by only a bounded distance. The local purification is part of that circuit, so no gap assumption about a prescribed mixed state is needed. Finite onsite stacking increases the local dimension and number of terms by a target-dependent finite amount.

\subsection{The exact row inequalities}
The row-$j$ coordinates are \eqref{eq:positions}; its ancilla lies at $(0,3j+3/4)$. All chain edges have length $\sqrt{5/4}$ and the purification gate has range $1$. The layout fits a fixed bounded-density decorated lattice, with unused sites placed in product states. At square radius $R=3j$, the active even sites satisfy $|i|\le2j<3j$ and $y=3j-1/4<R$, while odd sites and ancilla have $y>R$. For an older row $k<j$,
\begin{equation}
2k<3j,\qquad 3k+\tfrac34<3j,
\end{equation}
so every site of that component is inside the square. For $k>j$, even its lowest height $3k-1/4$ exceeds $3j$.

The upper $B$ wedge is $|x|<y/3$. Its intersection with the active row has threshold $j-1/12$, which includes the center and excludes the endpoints. For the perturbation window $M_j=\lfloor j/4\rfloor$,
\begin{equation}
2M_j\le j/2<j-1/12,\qquad M_j<j,
\end{equation}
so the selected retained endpoints remain in $B$ and away from the chain endpoints whenever the window is nonempty. This verifies the reduction at every $j$, rather than only at tested sizes.

The tensor product over rows is a well-defined state on the quasi-local algebra. Since every local observable intersects finitely many bounded-range gates, the bounded-depth circuit defines an automorphism there. Transporting the product dynamics through that automorphism yields the unique ground state and a unitarily equivalent GNS generator with gap $2$. One need not form a bounded infinite sum $H_0$ or a globally norm-convergent infinite tensor product of unitaries. The same argument applies after the depth-one perturbation. For a fixed stack, the perturbed interaction is analytic and $O(|\theta|+|\epsilon|)$ close in a local interaction norm, with constants independent of radius and potentially dependent on stack size.

\subsection{Pure spectators and their limitation}
For a pure component $|\psi\rangle$ supported on $ABC$, Schmidt functional calculus gives
\begin{equation}
\langle\psi|\rho_{AB}^{\,r}\rho_{BC}^{\,s}|\psi\rangle
=\langle\psi|\rho_C^{\,r}\rho_A^{\,s}|\psi\rangle>0.
\end{equation}
The right-hand operators commute and the state has no support on their relevant null spaces. The analogous identity for logarithms gives $J=0$. These are the pure-three-region identities of Ref.~\cite{gass_levin_renyi_current}. They guarantee harmless earlier rows for the two-power family. They do not guarantee real expectations for arbitrary alternating words; Appendix~\ref{app:controls} gives a counterexample.

\section{Positive-real replica Hermite interpolation}\label{app:hermite}
Use hyperbolic variables $\xi=\atanh a$, $\zeta=\atanh b$ and let
\begin{equation}
\mathcal F_{r,s}(\xi,\zeta)=\frac{\tanh(r\xi)\tanh(s\zeta)}{1+\tanh\xi\tanh(r\xi)+\tanh\zeta\tanh(s\zeta)}.
\end{equation}
For finitely many distinct $(r,s,p,q)$, $r,s>0$, define the tangent functions $\partial_r^p\partial_s^q\mathcal F_{r,s}$. We prove their independence together with $2\xi\zeta$.

Set $U_r=\tanh(r\xi)$ and
\begin{equation}
A_r(\xi)=1+\tanh\xi\tanh(r\xi)=\frac{\cosh((r+1)\xi)}{\cosh\xi\cosh(r\xi)}.
\end{equation}
The coefficient of $\zeta^{2k+1}$ in the expansion of $\mathcal F$ has highest $A_r$-pole term $(-1)^kU_rs^{k+1}A_r^{-k-1}$. Choose the largest remaining $r=r_*$ and $\xi_*=i\pi/[2(r_*+1)]$. At this point $A_{r_*}$ has a simple zero, $U_{r_*}\ne0$, and every smaller-$r$ term and its finite $r$ derivatives are analytic. Moreover,
\begin{equation}
\partial_r A_r(\xi_*)=\tanh(\xi_*)\,\xi_*\,\operatorname{sech}^2(r\xi_*)\ne0.
\end{equation}
Among labels at $r_*$ choose the largest derivative order $p_*$. Applying $\partial_r^{p_*}$ to $A_r^{-k-1}$ raises the pole to order $k+1+p_*$. Its leading factor contains the nonzero rising factorial $(k+1)(k+2)\cdots(k+p_*)$. Derivatives on other factors have lower pole order. The coefficient of this highest pole forces
\begin{equation}
\sum_{s,q}c_{r_*,s,p_*,q}\,\partial_s^q s^{k+1}=0\qquad(k\ge0).
\end{equation}
A finite combination of derivative-evaluation functionals at distinct nonzero nodes cannot annihilate every polynomial with zero constant term. Indeed, Hermite interpolation realizes arbitrary finite jets at those nodes, and multiplication by the variable is invertible on their finite jet spaces. Thus the polynomials $tQ(t)$ already span those data. All coefficients at $(r_*,p_*)$ vanish. Descending in $p$ and $r$, then removing $2\xi\zeta$, proves independence.

The physical evaluation-point, inverse-function, and amplification argument of Section~\ref{sec:finite} now applies, since finite replica derivatives commute with the analytic $g$ derivative and tensor addition. No complete rectangular list of derivatives is needed. Duplicate labels and permutations of the same mixed derivative are one constraint, not independent controls. All nodes remain strictly positive. Direct expansion at the excluded boundary gives \eqref{eq:boundaryidentity}, showing why arbitrary boundary jets plus $J$ would be false.

This proof concerns replica-index differentiation. It supplies neither joint replica/attenuation Hermite interpolation nor arbitrary finite nonzero perturbation-node interpolation. Those would require new independence arguments.

\section{The complete asymmetric density}\label{app:density}
\subsection{Prefix enumeration and both halves}
Let $c_L=\cos\alpha$, $s_L=\sin\alpha$, and similarly on the right. A selected odd-site generator leaves $X/Y$ on its traced odd site; all competing factors have $I/Z$ there, so the partial trace kills it. On each half the remaining even-site choice is absent, cosine, or sine. The odd-site incidence constraint requires that a preceding cosine choice occur exactly when the next choice is non-absent. Surviving sequences are therefore the empty sequence, a complete cosine sequence, or a cosine prefix terminated once by sine followed only by absences. A restart after termination fails the next incidence constraint.

The constraint does not use the other half's length or weight. The termination sums are explicitly
\begin{equation}\label{eq:terminations}
\begin{aligned}
L_0&=s_L\sum_{k=0}^{M_L-1}c_L^k\left(\prod_{i=-2N,-2N+2,\ldots,-2(M_L-k)-2}X_i\right)Y_{-2(M_L-k)},\\
T_0&=s_R\sum_{k=0}^{M_R-1}c_R^kY_{2(M_R-k)}\left(\prod_{i=2(M_R-k)+2,\ldots,2N}X_i\right).
\end{aligned}
\end{equation}
Empty sums are zero; the right product runs over even sites. The strings within a half anticommute, so their squared norm is the geometric sum $s_L^2\sum c_L^{2k}=1-x$, or $1-y$. Central $I$ allows either empty/terminated half, $X$ forces the full left prefix, $Z$ the full right prefix, and $Y$ both. Their coefficients are $1,\lambda_L,\lambda_R,\lambda_L\lambda_R$. This yields every term of \eqref{eq:rhoasym}.

For the minimal $M_L=M_R=1$ case, the product of the two sine termination branches already survives the odd-site trace. This is the $L_0T_0$ term. Its trace contribution to the real cross moment is $(1-x)(1-y)$. Dropping it is not justified by separate one-half calculations.

\subsection{An independent four-dimensional trace representation}
Take
\begin{equation}
P=X\otimes I,\quad Q=Z\otimes X,\quad R=Y\otimes X,\quad
L_0=h_0 Z\otimes I,\quad T_0=k_0 I\otimes Z,
\end{equation}
and set $\lambda_L=l$, $\lambda_R=r_0$, $h_0^2=1-l^2$, $k_0^2=1-r_0^2$. Use the normalized $4\times4$ expression corresponding to \eqref{eq:rhoasym}. For $V_A=alP+L_0$, $V_B=br_0Q+T_0$, direct matrix algebra gives
\begin{equation}\label{eq:matrixchecks}
\begin{aligned}
\Tr\rho&=1,&V_A^2&=(a^2l^2+h_0^2)I,&V_B^2&=(b^2r_0^2+k_0^2)I,\\
\Tr\rho V_A&=a^2l^2+h_0^2,&\Tr\rho V_B&=b^2r_0^2+k_0^2,\\
\Tr\rho V_AV_B&=h_0^2k_0^2+a^2l^2k_0^2+b^2r_0^2h_0^2-iabg l^2r_0^2,\\
i\Tr\rho[V_A,V_B]&=2abg l^2r_0^2.
\end{aligned}
\end{equation}
The scalar substitutions $x=l^2$, $y=r_0^2$ recover \eqref{eq:kappaeta}. Functional calculus of the normalized involutions then gives \eqref{eq:FH}. This finite representation checks the trace identities; it does not by itself identify the prepared many-qubit state with that representation or prove positivity. The prefix preparation argument supplies the separate analytic link.

\subsection{Version-specific comparison}
Equation (C5) of the inspected arXiv version 2405.15892v1 of Ref.~\cite{gass_levin_spurious} displays individual termination sums without the products needed for the complete asymmetric density above. The omitted $L_0T_0$, $PT_0$, and $L_0Q$ contributions affect the real part of the two-power overlap. The predecessor's final imaginary commutator and its erasure conclusion remain intact. We do not infer the content of an uninspected journal supplement or assert that every later presentation has the same omission. The density comparison is a derivational clarification, not the source of the finite-transcript contribution.

\section{Analytic independence and its algebraic core}\label{app:independence}
\subsection{Fixed branch neighborhoods}
The tangent relation in Section~\ref{sec:proofmixed} starts on the physical open set $\mathcal U$. Each term is real analytic throughout the connected square $0<a,b<1$: integer denominators are positive there, and each required endpoint derivative is analytic. The identity therefore continues to a germ near $(1,1)$. This continuation does not require physical preparation outside the Bloch ball.

Choose small punctured discs about $a=b=1$ and one smaller $x,y$ polydisc about $(1,1)$. The square roots $d_A,d_B$ remain near $+1$; $1+d_A,1+d_B,x,y$ and the finitely many rational denominators are nonzero. Equation~\eqref{eq:branch} follows from $1-d_A^2=(1-a^2)x$. A positively oriented $a$ loop changes only its indicated logarithm by $2\pi i$, hence changes $\atanh d_A$ by $-\pi i$. The analogous $b$ loop is independent. The double difference in \eqref{eq:monodromy} holds on the same $x,y$ neighborhood, so it can be differentiated directly.

Expanding $(1-zx)^{-1/2}(1-wy)^{-1/2}$ gives nonzero central-binomial coefficients times $z^mw^n x^my^n$. Including the numerator $xy$ and differentiating at $(1,1)$ produces the falling factorials in \eqref{eq:falling}. Fixing $n$ eliminates a polynomial in $m$; repeating in $n$ eliminates all coefficients. No identity at unevaluated $x,y$ has been presumed from one among their endpoint derivatives.

\subsection{Conic residues and squarefreeness}
At $x=y=1$ set $A=a^2$, $B=b^2$, $C=1+A+B$. Then $D=C$, $D_x=2A-C$, $D_y=2B-C$, and $D_{xy}=1-A-B$. Only $n$ separate first derivatives of $D^{-1}$ produce pole order $n+1$. A derivative on the numerator or a $D_{xy}$ factor lowers the order. This proves \eqref{eq:residue}. Equivalently, putting $X=x-1,Y=y-1$ in $D=C+UX+VY+WXY$ gives a coefficient recurrence whose highest denominator powers reduce to $(-1)^n\binom niU^iV^j$ modulo $C$. Multiplication by $i!j!$ gives the same residue.

The polynomial $1+a^2+b^2$ is irreducible over $\C$: its projective homogeneous quadratic is nonsingular, whereas a product of two lines would be singular. On its generic locus one may divide by $ab$. A residue relation among \eqref{eq:shell} is an ordinary polynomial identity in $A$. Its triangular coefficient matrix has determinant $(-1)^{n(n+1)/2}$, so all coefficients vanish. Sparse shells follow as subsets of the complete independent shell.

For natural $k$, $p_k(t)=[(1+t)^k+(1-t)^k]/2$ is squarefree in characteristic zero, including the constant cases $k=0,1$. For $k\ge2$, a simultaneous root of $p_k$ and $p'_k$ would give $(1+t)^{k-1}=(1-t)^{k-1}=v$. Then $2p_k=2v=0$, forcing both $1+t$ and $1-t$ to vanish, a contradiction. This root argument is the analytic exposition over $\C$; the formal supplement gives a divisibility proof over every characteristic-zero field using the actual polynomial derivative.

Specialization in \eqref{eq:integerD} gives $D_{r,s}(0,b)=p_s(b)+bq_s(b)=p_{s+1}(b)$, a nonzero polynomial with value $1$ at zero. Therefore $C^2\nmid D_{r,s}$. Since the conic is irreducible, its valuation in an integer denominator is at most one. This last passage from algebraic divisibility to meromorphic pole order is analytic, not included in the formal theorem.

\subsection{Physical analytic inversion}
For the mixed map, all requested response derivatives are analytic jointly in the finitely many $g_j$ and in a common attenuation neighborhood. Select physical basepoints with positive margins first. The inverse function theorem applies to a finite-dimensional map on this strict physical neighborhood, not to its continuation near the complex poles. The poles prove independence; they are not proposed control settings. Integer amplification then produces arbitrary finite real targets. It supplies neither interval-certified numerical parameters nor a conditioning or efficiency theorem.

\section{Erasure bounds and the crossover}\label{app:bounds}
For $\mathcal A(d)=\atanh(d)/d$, $0\le d<1$, the positive series gives
\begin{equation}
\mathcal A(d)=1+\sum_{n\ge1}\frac{d^{2n}}{2n+1}
\le1+\tfrac12\log\frac1{1-d^2}.
\end{equation}
Let $h_a(x)=x\mathcal A(\sqrt{1-(1-a^2)x})$. The integral form
\begin{equation}
h_b(y)=\int_0^1\frac{y\,dt}{1-t^2+(1-b^2)yt^2}
\end{equation}
is increasing in $y$, so $h_b(y)\le\atanh(b)/b$. With $q=1-a^2$ and $T_*=a|g|\atanh b$, the single-layer commutator obeys
\begin{equation}\label{eq:Jintermediate}
|J|=2ab|g|h_a(x)h_b(y)
\le x\{[2+\log(1/x)]T_*+T_*\log(1/q)\}.
\end{equation}
Bloch positivity gives two uniform estimates:
\begin{equation}
\begin{aligned}
2T_*&\le(a^2+g^2)\atanh b\le(1-b^2)\atanh b\le b\le1,\\
2T_*\log(1/q)&\le\frac{a^3}{1-b^2}\,\frac{2b|g|}{q}\le a\le1.
\end{aligned}
\end{equation}
For the second, use $\log(1/q)\le a^2/q$, $\atanh b\le b/(1-b^2)$, $2b|g|\le b^2+g^2\le q$, and $1-b^2\ge a^2$. Substitution in \eqref{eq:Jintermediate} proves the $x$ bound in \eqref{eq:Jbound}; exchange the halves for the other. Absolute values extend the result to signs of $a,b$, and zero parameters follow continuously. No fixed distance from the Bloch boundary is required.

On $y=1$ and at any fixed interior point with $abg\ne0$,
\begin{equation}
h_a(x)=\frac{x}{2}\log\frac{4}{(1-a^2)x}+o(x),\qquad
\frac{J(x,1)}{x\log(1/x)}\longrightarrow ag\atanh b.
\end{equation}
Thus the optimal order of the supremum in this family is $\Theta(x\log(1/x))$ on a one-half ray; no sharp constant is claimed. For the diagonal phase bound, $|abg|\le1/(3\sqrt3)$ and $d_Ad_B\ge1-\tau$ yield \eqref{eq:diagonalbound}.

For the exact first-contact statement let $R(\tau)=\mathcal R(\tau,\tau)$ for a fixed stack, extend $R(0)=0$, and suppose $R(1)\ne0$. Fix $0<\delta<|R(1)|$ and define
\begin{equation}
t_\delta=\max\{\tau\in[0,1]:|R(\tau)-R(1)|\ge\delta\}.
\end{equation}
Continuity gives $0<t_\delta<1$ and equality at the boundary. Since $\cos^{2M}\theta$ decreases from one, the first contact with the tolerance threshold is exactly
\begin{equation}
\theta_\delta(M)=\arccos(t_\delta^{1/(2M)})
=\sqrt{-\log(t_\delta)/M}\,[1+O(M^{-1})].
\end{equation}
The largest violating attenuation selects the first contact even with tangencies, overshoots, or sign changes. For a phase, this statement uses the canonical lift; taking $R=J$ avoids any circular interpretation. The constants depend on the fixed stack and tolerance.

\section{The periodic registered-cut variant}\label{app:periodic}
The geometry input here is the honeycomb circuit and cut reduction in Ref.~\cite{gass_levin_spurious}, Figures 3--4. Its black $CZ$ edges and disjoint oriented blue gates admit registered growing trapezoidal regions with a microscopic protrusion. Regional gate removal leaves exactly one component meeting all four regions, with target $0$ in $B$ and control $1$ in $D$. Other components meet at most three regions. We use this published support reduction rather than assert a new coordinate-level reconstruction.

Attach one ancilla at the control endpoint of each blue edge. It belongs to the control's spatial region under every cut and has no black edges. Replace the blue block by
\begin{equation}
V'_{1\to0}=\mathrm{CNOT}_{1\to0}W_{0,\mathrm{anc}(1)},
\end{equation}
where $W$ prepares the desired purification of $(I+aX+gY+bZ)/2$ on target and ancilla from $|00\rangle$. The new block occupies exactly the same two endpoint locations as the old one. Any block removable by the source's regional support criterion remains removable. A retained ancilla is only a leaf inside an existing endpoint region, so it joins no distinct components and introduces no new region into a component.

The active component therefore contains the purified gadget, with its ancilla genuinely in $D$. Pure components supported in at most three regions have positive two-power overlaps and zero $J$~\cite{gass_levin_renyi_current}. The entire positive-index phase function reduces to the active gadget. Repeat each stack's finite list of control parameters periodically. Conjugation of the product parent gives a periodic, finite-range, finite-depth-trivial parent with the same gap, and Theorem~\ref{thm:hermite} supplies arbitrary finite positive-node Hermite data and $J$ along this cut family.

This is a tradeoff: periodic Hamiltonian with the predecessor's registered cuts, rather than inhomogeneous rows with fixed expanding squares. It establishes neither periodic mixed perturbation flatness nor stability under smooth or freely displaced cuts.

\section{Finite controls and retained failures}\label{app:controls}
\subsection{What the numerical records do and do not witness}
The preserved construction records include physical high-precision fits for selected finite transcripts, unphysical roots that were rejected, failed convergence attempts, and large axial-flat stacks. Residual size is not a proof that a printed decimal point is an exact solution. The existence theorems stand independently of those fits. No refit was performed to create Figures~\ref{fig:geometry}--\ref{fig:crossover}; the latter use declared analytic formulas and explicit illustrative parameters.

For the frozen 7,168-layer axial-flat example, the mixed second derivatives divided by $M$ are approximately $-4.52579144112949$ for $\Phi_{1,1}$ and $-15.8417598685048$ for $J$. For the 46,137,344-layer example they have the values in \eqref{eq:adverse}. Both are countercontrols: two flat coordinate axes leave the difference $\mathcal R_x-\mathcal R_y$ unconstrained. The large example's very small diagonal residual and large mixed derivative are consistent, not evidence of mixed flatness. Its layer count is a substantial resource warning, not an efficient synthesis result.

The original finite phase/J fits also disagree with out-of-sample replica values. For example, the retained $J$-plus-four-diagonal fit has lifted diagonal phase approaching approximately $-4.70379$ at large replica index, rather than the benchmark limit $-\pi/12$. This decimal observation is not used as a theorem. Within the positive-$a,b$ finite gadget family, exponential convergence in replica index follows from \eqref{eq:pqu}; it does not establish a universal invariant for general trivial states with arbitrary entanglement spectra.

\subsection{An exact asymmetric-word counterexample}
Let a three-qubit pure state have unnormalized amplitudes, in computational order,
\begin{equation}
(-2-i,\,-2-2i,\,1-2i,\,2i,\,2+i,\,2,\,-2-2i,\,-2),
\end{equation}
whose squared norm is $43$. Put $A_0=\rho_{AB}\otimes I_C$, $B_0=I_A\otimes\rho_{BC}$. Exact Gaussian-integer arithmetic gives
\begin{equation}
\Tr\rho A_0B_0A_0^2B_0
=\frac{685759277+179264i}{6321363049}.
\end{equation}
Its imaginary part is nonzero although the component is pure on $ABC$. The corresponding $A_0B_0A_0B_0$ value is real, $22197647/147008443$. This controls a failed extension of the spectator argument; it is not a claim that complex multipartite invariants are newly discovered here.

\subsection{Literature versions and a withdrawn lead}
The bibliography pins the inspected versions, in particular Gass--Levin 2512.20608v3, Russo--Mari 2402.04000v3, and Sopenko 2509.01711v2. Historical versions remain in the source comparison record but do not replace those version-pinned texts. Shuai Zeng's 2604.22627 was withdrawn in v2 on 11 August 2026; it is excluded from affirmative scientific support and from the cited bibliography here. The acquisition record also flags a malformed stream in the retained Zou--Haah v2 PDF; no equation-level claim relies on the affected material. Acquisition and comparison do not amount to an independent proof audit of every cited work.

\section{Accepted formal scope and unformalized joins}\label{app:formal}
The scoped supplement used Lean 4.35.0, compiler commit \texttt{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}, and mathlib revision \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. Four inherited modules and four new primary modules compiled; two further audit/control modules bring the owned module count to ten. Statement counts include helpers.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}l r X@{}}
\toprule
Module group & Statements & Accepted content\\\midrule
Inherited Pauli, Prefix, Trace, PolynomialCore & 34 & Explicit finite local gates, all-length prefix/weight classification, products of defined local traces, and explicit no-common-zero algebra.\\
ReplicaPolynomial & 10 & Standard $P_n=(1+X)^n+(1-X)^n$, actual derivative, links to inherited expressions, normalization, recurrence and nonvanishing.\\
ReplicaSquarefree & 4 & Standard squarefreeness of raw and normalized polynomials for all natural indices over characteristic-zero fields.\\
DenominatorSpecialization & 7 & Iterated polynomial denominator, exact double evaluation, nonzero specialization, and exclusion of a squared conic factor.\\
AsymmetricTrace & 13 & Actual $4\times4$ complex matrices, normalization, marginal squares and moments, cross terms, ordered moments, and signed commutator.\\\bottomrule
\end{tabularx}
\end{center}

The raw polynomial has $P_n(0)=2$, while normalized $p_n=P_n/2$ has value $1$. The derivative theorem invokes the inherited no-common-zero certificate rather than assuming squarefreeness. The denominator is a genuine iterated polynomial in $K[b][a]$. Its evaluation at $a=0$ is the nonzero $p_{s+1}(b)$; standard squarefreeness excludes $(1+b^2)^2$ and hence the squared conic. These algebraic facts hold over every characteristic-zero field. The trace identities hold over arbitrary complex scalar parameters; their real physical specialization does not turn positivity into a formal conclusion.

A separate clean import using only compiled objects for owned proof modules printed full signatures and axioms for all 68 named statements. Five acceptance examples passed, including index zero, normalized squarefreeness, conic exclusion, and concrete matrix moments. The reported union of axioms was \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. No \texttt{sorryAx} or custom axiom occurred. Negative controls for a reversed commutator sign, an omitted $L_0T_0$ term, and raw/normalized confusion each left an unsolved false goal, as intended.

The following joins are not formalized: the all-size tensor/partial-trace identification with the prepared density; positivity of that physical density from the compiler; logarithmic functional calculus and analytic continuation; conic meromorphic valuations; joint functional independence; inverse-function inversion and finite amplification; physical-angle jet compatibility and its polynomial-in-$M$ obstruction; infinite rows, quasi-local dynamics, gap transport, and topological interpretation. The optional all-order conic-shell basis module was deferred. Passing algebraic checks therefore does not certify the analytic or physical theorem in full.

The review package preserves source bindings, statement inventories, compiler receipts, and unsuccessful development logs separately from accepted statements. Reproduction uses a pinned existing Lean/mathlib environment; it has not been established as a clean-machine public release. The full inherited archive remains unchanged.

%% file: c171_manuscript.bbl
\begin{thebibliography}{23}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Kim et~al.(2021{\natexlab{a}})Kim, Shi, Kato, and
  Albert]{kim_etal_prl}
Isaac~H. Kim, Bowen Shi, Kohtaro Kato, and Victor~V. Albert.
\newblock {Chiral central charge from a single bulk wave function},
  2021{\natexlab{a}}.
\newblock URL \url{https://arxiv.org/abs/2110.06932v2}.
\newblock arXiv:2110.06932v2.

\bibitem[Kim et~al.(2021{\natexlab{b}})Kim, Shi, Kato, and
  Albert]{kim_etal_prb}
Isaac~H. Kim, Bowen Shi, Kohtaro Kato, and Victor~V. Albert.
\newblock {Modular commutator in gapped quantum many-body systems},
  2021{\natexlab{b}}.
\newblock URL \url{https://arxiv.org/abs/2110.10400v1}.
\newblock arXiv:2110.10400v1.

\bibitem[Gass and Levin(2024)]{gass_levin_spurious}
Julian Gass and Michael Levin.
\newblock {Many-body systems with spurious modular commutators}, 2024.
\newblock URL \url{https://arxiv.org/abs/2405.15892v1}.
\newblock arXiv:2405.15892v1.

\bibitem[Gass and Levin(2025)]{gass_levin_renyi_current}
Julian Gass and Michael Levin.
\newblock {R{\'e}nyi-like entanglement probe of the chiral central charge},
  2025.
\newblock URL \url{https://arxiv.org/abs/2512.20608v3}.
\newblock arXiv:2512.20608v3.

\bibitem[Sheffer et~al.(2025)Sheffer, Fan, Stern, Berg, and Ryu]{sheffer_etal}
Yarden Sheffer, Ruihua Fan, Ady Stern, Erez Berg, and Shinsei Ryu.
\newblock {Probing chiral topological states with permutation defects}, 2025.
\newblock URL \url{https://arxiv.org/abs/2512.04649v2}.
\newblock arXiv:2512.04649v2.

\bibitem[Brown et~al.(2004)Brown, Harrow, and Chuang]{brown_harrow_chuang}
Kenneth Brown, Aram Harrow, and Isaac Chuang.
\newblock {Arbitrarily accurate composite pulses}, 2004.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0407022v2}.
\newblock arXiv:quant-ph/0407022v2.

\bibitem[Low et~al.(2013)Low, Yoder, and Chuang]{low_yoder_chuang}
Guang~Hao Low, Theodore~J. Yoder, and Isaac~L. Chuang.
\newblock {Optimal arbitrarily accurate composite pulse sequences}, 2013.
\newblock URL \url{https://arxiv.org/abs/1307.2211v2}.
\newblock arXiv:1307.2211v2.

\bibitem[Temme et~al.(2016)Temme, Bravyi, and Gambetta]{temme_bravyi_gambetta}
Kristan Temme, Sergey Bravyi, and Jay~M. Gambetta.
\newblock {Error mitigation for short-depth quantum circuits}, 2016.
\newblock URL \url{https://arxiv.org/abs/1612.02058v3}.
\newblock arXiv:1612.02058v3.

\bibitem[Russo and Mari(2024)]{russo_mari}
Vincent Russo and Andrea Mari.
\newblock {Quantum error mitigation by layerwise Richardson extrapolation},
  2024.
\newblock URL \url{https://arxiv.org/abs/2402.04000v3}.
\newblock arXiv:2402.04000v3.

\bibitem[Yang(2026)]{yang}
Tai~Hsuan Yang.
\newblock {Modular commutator as a robust topological invariant and approximate
  Markovianity}, 2026.
\newblock URL \url{https://arxiv.org/abs/2609.09019v1}.
\newblock arXiv:2609.09019v1.

\bibitem[Sopenko(2025)]{sopenko}
Nikita Sopenko.
\newblock {Reflection positivity and a refined index for 2d invertible phases},
  2025.
\newblock URL \url{https://arxiv.org/abs/2509.01711v2}.
\newblock arXiv:2509.01711v2.

\bibitem[Landini et~al.(2014)Landini, Fattori, Pezze, and Smerzi]{landini_etal}
M.~Landini, M.~Fattori, L.~Pezze, and A.~Smerzi.
\newblock {Phase-noise protection in quantum-enhanced differential
  interferometry}, 2014.
\newblock URL \url{https://arxiv.org/abs/1409.1703v1}.
\newblock arXiv:1409.1703v1.

\bibitem[Proctor et~al.(2017)Proctor, Knott, and Dunningham]{proctor_etal_long}
T.~J. Proctor, P.~A. Knott, and J.~A. Dunningham.
\newblock {Networked quantum sensing}, 2017.
\newblock URL \url{https://arxiv.org/abs/1702.04271v1}.
\newblock arXiv:1702.04271v1.

\bibitem[Bohnet-Waldraff et~al.(2017)Bohnet-Waldraff, Braun, and
  Giraud]{bohnet_waldraff_etal}
Fabian Bohnet-Waldraff, Daniel Braun, and Olivier Giraud.
\newblock {Entanglement and the truncated moment problem}, 2017.
\newblock URL \url{https://arxiv.org/abs/1704.02277v1}.
\newblock arXiv:1704.02277v1.

\bibitem[Ye et~al.(2025)Ye, Liu, and Deng]{ye_liu_deng}
Qi~Ye, Zhenhuan Liu, and Dong-Ling Deng.
\newblock {Exponential Advantage from One More Replica in Estimating Nonlinear
  Properties of Quantum States}, 2025.
\newblock URL \url{https://arxiv.org/abs/2509.24000v1}.
\newblock arXiv:2509.24000v1.

\bibitem[Burgarth and Yuasa(2011)]{burgarth_yuasa}
Daniel Burgarth and Kazuya Yuasa.
\newblock {Quantum System Identification}, 2011.
\newblock URL \url{https://arxiv.org/abs/1104.0583v1}.
\newblock arXiv:1104.0583v1.

\bibitem[Zhang and Sarovar(2014)]{zhang_sarovar_hamiltonian}
Jun Zhang and Mohan Sarovar.
\newblock {Quantum Hamiltonian identification from measurement time traces},
  2014.
\newblock URL \url{https://arxiv.org/abs/1401.5780v2}.
\newblock arXiv:1401.5780v2.

\bibitem[Zhang and Sarovar(2015)]{zhang_sarovar_open}
Jun Zhang and Mohan Sarovar.
\newblock {Identification of open quantum systems from observable time traces},
  2015.
\newblock URL \url{https://arxiv.org/abs/1503.06918v2}.
\newblock arXiv:1503.06918v2.

\bibitem[Zang(2026{\natexlab{a}})]{zang_modular_flow}
Yunlong Zang.
\newblock {Entanglement Measure Response to Modular Flow and Chiral Topological
  Phases}, 2026{\natexlab{a}}.
\newblock URL \url{https://arxiv.org/abs/2603.09717v1}.
\newblock arXiv:2603.09717v1.

\bibitem[Zou and Haah(2016)]{zou_haah}
Liujun Zou and Jeongwan Haah.
\newblock {Spurious Long-range Entanglement and Replica Correlation Length},
  2016.
\newblock URL \url{https://arxiv.org/abs/1604.06101v2}.
\newblock arXiv:1604.06101v2.

\bibitem[Williamson et~al.(2018)Williamson, Dua, and
  Cheng]{williamson_dua_cheng}
Dominic~J. Williamson, Arpit Dua, and Meng Cheng.
\newblock {Spurious topological entanglement entropy from subsystem
  symmetries}, 2018.
\newblock URL \url{https://arxiv.org/abs/1808.05221v2}.
\newblock arXiv:1808.05221v2.

\bibitem[Zang(2026{\natexlab{b}})]{zang}
Yunlong Zang.
\newblock {Chiral Central Charge from Real-Space Twist Operator Correlator},
  2026{\natexlab{b}}.
\newblock URL \url{https://arxiv.org/abs/2610.08788v1}.
\newblock arXiv:2610.08788v1.

\bibitem[Sheffer(2026)]{sheffer_locally_achiral}
Yarden Sheffer.
\newblock {Universal entanglement probes of topological order and
  locally-achiral manifolds}, 2026.
\newblock URL \url{https://arxiv.org/abs/2606.18361v1}.
\newblock arXiv:2606.18361v1.

\end{thebibliography}
